\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[bookmarksnumbered,unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Nonvanishing of central derivatives for quadratic twists of given conductor degree on PGL2 over global function fields},
  pdfsubject={},pdfauthor={}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{mainthm}{Theorem A}
\numberwithin{equation}{section}

\newcommand{\A}{\mathbb{A}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\ff}{\mathfrak{f}}

\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\divisor}{div}

\DeclareMathOperator{\Sw}{Sw}

\newcommand{\E}{\mathbb E}

\newcommand{\cC}{\mathcal C}
\newcommand{\eps}{\epsilon}
\newcommand{\di}{d_\infty}
\newcommand{\De}{D_{\mathrm{even}}}
\newcommand{\Do}{D_{\mathrm{odd}}}
\newcommand{\one}{\mathbf{1}}
\allowdisplaybreaks[1]

\title[Central derivatives of quadratic twists over function fields]{Nonvanishing of central derivatives of quadratic twists  on $\mathrm{PGL}_2$ over global function fields}
\author{Xu Song}
\address{School of Mathematical Sciences, Hebei Normal University, Shijiazhuang, Hebei 050024, China}
\email{songx@hebtu.edu.cn}

\author{Yiru Wang}
\address{School of Mathematical Sciences, Nanjing Normal University of Special Education, Nanjing, Jiangsu 210038, China}
\email{wangyiru@amss.ac.cn}

\author{Wei Xiong}
\address{School of Mathematics, Hunan University, Changsha, Hunan 410082, China.}
\email{weixiong@amss.ac.cn}

\date{December 31, 2026}

\begin{document}
\begin{abstract}
Let $F$ be a global function field of  characteristic $p$, and let $\pi$ be an irreducible cuspidal automorphic representation of $\mathrm{PGL_2}(\mathbb{A}_F)$. When $\epsilon(1/2,\pi) = -1$, given any finite set $\Sigma$ of places of $F$ and positive real numbers $\{\delta_v\}_{v\in\Sigma}$, we prove unconditionally that for $p\neq 2$ there exist infinitely many distinct square classes in $F^\times/(F^\times)^2$ admitting representatives $\xi\in F^\times$ such that $|\xi-1|_v<\delta_v$ for all $v\in\Sigma$ and $L'(1/2,\pi\otimes\eta_\xi)\neq 0$, where $\eta_\xi$ is the quadratic Hecke character attached to $F(\sqrt{\xi})/F$. In characteristic $p=2$, we prove the corresponding theorem for separable Artin--Schreier quadratic extensions $y^2+y=\alpha$ with $|\alpha|_v<\delta_v$ for all $v\in\Sigma$. For  any finite set $S$ of places containing the ramified places of $\pi$, we show that among all separable quadratic extensions split at $S$ of conductor degree $2n$, the lower limiting proportion of twists with a simple central zero is at least $1/4$ as $n\to\infty$. We also record how the analogous number-field result follows from Friedberg--Hoffstein's theorem.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $F$ be a global function field with characteristic $p$ and field of constants  $\F_Q$. Then it is the function field of a smooth projective geometrically connected curve $X$ over $\F_Q$.
Write $\A_F$ for the adele ring of $F$ and $|X|$ for the set of its places.
Fix an irreducible cuspidal automorphic representation $\pi$ of $\PGL_2(\A_F)$.
Given local conditions at finitely many places, we ask for separable quadratic extensions $E/F$ such that
\[
  L(1/2,\pi\otimes\eta_{E/F})=0,\qquad
  L'(1/2,\pi\otimes\eta_{E/F})\ne0,
\]
where $\eta_{E/F}$ is the associated quadratic Hecke character.
The distinction between a simple zero and a nonzero derivative matters when the sign is positive (Remark~\ref{rem:obstruction}).
Our main result concerns exact conductor degrees over the original field $F$.

\subsection*{Twists of given conductor degree}
For a finite set $S$ of places of $F$ and an integer $n$, and let $\mathcal H_S(n)$ be the set of separable quadratic extensions $E/F$, up to $F$-isomorphism, split at every place of  $S$ and with $\deg\ff(\eta_{E/F})=2n$, where $\ff(\eta)$ denotes the conductor divisor of the character $\eta$. Write $Q_v=Q^{\deg v}$, $g_X$ for the genus, $h_F$ for the order of the degree-zero divisor class group, and $\zeta_X(s)=\prod_v(1-Q_v^{-s})^{-1}$ for $\Re s>1$.

\begin{mainthm}
Let $F$ be a global function field with arbitrary characteristic, let $\pi$ be an irreducible cuspidal automorphic representation of $\PGL_2(\A_F)$, and let  $S$ be a finite set of places of $F$.

(i) We have
\begin{equation}\label{eq:exact-count}
 \#\mathcal H_S(n)\sim C_{X,S}Q^{2n},\qquad
 C_{X,S}=\frac{2h_F Q^{1-g_X}}{(Q-1)\zeta_X(2)}
           \prod_{v\in S}\frac{1}{2(1+Q_v^{-1})}.
\end{equation}

(ii) If $\eps(1/2,\pi)=-1$ and $S$ contains all ramified places of $\pi$, then
\begin{equation}\label{eq:exact-rank}
 \liminf_{n\to\infty}
 \frac{\#\{E\in\mathcal H_S(n):\ord_{s=1/2}L(s,\pi\otimes\eta_{E/F})=1\}}
      {\#\mathcal H_S(n)}
 \ge \frac14 .
\end{equation}
\end{mainthm}

In particular the extensions counted in the numerator have positive lower density among \emph{all} separable quadratic extensions ordered by conductor degree (Corollary~\ref{cor:conductor}).

Section~\ref{sec:exact} proves Theorem~A in both characteristics. In odd characteristic the zero divisor of a section is the conductor plus twice an effective divisor. In characteristic two we allow poles bounded by $2D$ before Artin--Schreier reduction, so the conductor divides $2D$. In either case M\"obius inversion removes the extra divisor from the count and from the prime sums in the explicit formula.

\subsection*{Background}
The approximation at $1$ in Theorem~\ref{thm:odd-char} below parallels the local prescription in the number-field results of Waldspurger~\cite[Th\'eor\`eme~4]{Wal91} and Friedberg--Hoffstein~\cite[Theorem~B(1)]{FH95} for nonvanishing of central values with sign $+1$. We record the negative-sign comparison in Proposition~\ref{prop:number-field}.

Over function fields, Katz~\cite{Kat02} studies monodromy in families of twisted $L$-functions, with equidistribution as the field of constants grows. Under suitable tameness hypotheses, Ulmer~\cite[Theorem~5.2 and \S11.3.2]{Ulm05} obtains nonvanishing, or simple vanishing in forced cases, with prescribed local behavior. His theorem takes the twisting degree prime to $p$ and gives its conclusion over $F\F_{Q^n}$ for sufficiently large admissible $n$. Even for quadratic twists in odd characteristic it gives no guarantee at $n=1$.

In odd characteristic Fisher and Friedberg~\cite{FF03} establish rationality and functional equations for double Dirichlet series of quadratic twists of $\GL_2$. A list of possible poles alone does not give infinitude for derivatives in a prescribed local class. One would still need to show that a polar term survives projection and differentiation and to control repetitions from square factors. Compare~\cite[\S3.1]{CFH06}. We focus on the quantitative conclusion for the full family of a given conductor degree and make no priority claim for qualitative infinitude.

For elliptic curves over $\F_q(t)$, Bui, Florea, Keating and Roditty-Gershon~\cite{BFKRG20} studied moments of central values and derivatives. Under additional hypotheses on the curve, Comeau-Lapointe~\cite{CL22} obtained a lower bound of $3/8$ for the proportion of analytic rank one in the full family, arising from $3/4$ in the negative-sign half. His one-level density has Fourier support in $(-1,1)$. Meisner and S\"odergren~\cite{MS22} refined the quadratic-twist analysis and also studied cubic twists. For the distribution of zeros of Artin--Schreier $L$-functions themselves, see Entin~\cite{En12}.

Our argument uses support in $(-1/2,1/2)$ and works over the original $F$ for every $\pi$ as above. Over $\Q$, Heath-Brown~\cite{HB04} used the explicit formula under the generalized Riemann hypothesis to bound the average analytic rank in quadratic twist families of elliptic curves by $3/2$. Here the Riemann hypothesis for the relevant $L$-functions is known, so the argument is unconditional.

\subsection*{Families with a single pole and local approximation}
Write $|a|_v=Q_v^{-\ord_v(a)}$.
A quadratic character in this paper is continuous of order dividing two. We specify nontriviality when an extension is required.
For $p\ne2$, $\eta_f$ denotes the character of the square class of $f\in F^\times$.
For $p=2$, put $\wp(z)=z^2+z$ and write $\eta_\alpha$ for the character of the class of $\alpha\in F$ in $F/\wp(F)$ defined by $y^2+y=\alpha$.
In either case the identity class gives the trivial character. Put
\[
 r_\eta=\ord_{s=1/2} L(s,\pi\otimes\eta),\qquad
 r_f=r_{\eta_f},\qquad r_\alpha=r_{\eta_\alpha}.
\]
We sometimes write $\eps(\pi)$ for $\eps(1/2, \pi)$. We use the same subscript for a parameter and its class when no confusion can arise.

\begin{theorem}[Odd characteristic]\label{thm:odd-char}
Let $F$ be a global function field with characteristic $p\ne2$. Let $\pi$ be an irreducible cuspidal automorphic representation of $\PGL_2(\A_F)$ with $\eps(1/2,\pi)=-1$. Let $\Sigma$ be a finite set of places of $F$, and let $\delta_v>0$ for each $v\in \Sigma$. Then there are infinitely many distinct nontrivial classes in $F^\times/(F^\times)^2$ admitting representatives $\xi \in F^{\times}$ such that
\begin{enumerate}
\item[(i)] $|\xi-1|_v < \delta_v$ for every $v\in\Sigma$, and
\item[(ii)] $L'(1/2,\pi\otimes\eta_\xi)\neq 0$.
\end{enumerate}
More precisely, let $S$ be the union of $\Sigma$ and the ramified places of $\pi$, choose any auxiliary place $\infty$ (of degree $\di$ and with $t_\infty$ a uniformizer there), and let $\cA_m\subset L(2m\cdot\infty)$ be the family of Section~\ref{sec:single}, with leading coefficient one at $\infty$ and value one on $S\setminus\{\infty\}$.
Let $\cC_m$ be its image in $F^\times/(F^\times)^2$.
There is a constant $\kappa>0$, depending only on $X$, $S_0=S\cup\{\infty\}$ and the family normalization, such that
\[
 |\cC_m|=(\kappa+o(1))|\cA_m|\asymp Q^{2m\di},
 \qquad
 \liminf_{m\to\infty}
 \frac{\#\{a\in\cC_m:r_a=1\}}{|\cC_m|}\ge\frac14 .
\]
The same lower bound holds for the proportion of parameters $f\in\cA_m$ with $r_f=1$.
In particular, $\cC_m$ contains $\gg Q^{2m\di}$ distinct classes with a simple central zero.
\end{theorem}

\begin{theorem}[Characteristic two]\label{thm:char-two}
Let $F$ be a global function field with characteristic $2$. Let $\pi$ be an irreducible cuspidal automorphic representation of $\PGL_2(\A_F)$ with $\eps(1/2,\pi)=-1$. Let $\Sigma$ be a finite set of places of $F$, and let $\delta_v>0$ for each $v\in \Sigma$. Then there are infinitely many distinct separable quadratic extensions $E_{\alpha}/F$ ($y^2+y=\alpha$) admitting representatives $\alpha\in F$ such that
\begin{enumerate}
\item[(i)] $|\alpha|_v < \delta_v$ for every $v\in\Sigma$, and
\item[(ii)] $L'(1/2,\pi\otimes\eta_\alpha)\neq 0$.
\end{enumerate}
Let $S$ be the union of $\Sigma$ and the ramified places of $\pi$, choose $\infty\notin S$ and let $\cA_m$ be the single-pole family of Section~\ref{sec:single}, with pole order $2m+1$ at $\infty$.
Every parameter satisfies the approximation conditions and every character has conductor $(2m+2)\cdot\infty$. The image $\overline{\cA}_m$ of $\cA_m$ in $F/\wp(F)$ satisfies
\[
 |\overline{\cA}_m|=2^{1-|S|}Q^{m\di}\quad\text{for all sufficiently large }m,
 \qquad
 \liminf_{m\to\infty}
 \frac{\#\{a\in\overline{\cA}_m:r_a=1\}}{|\overline{\cA}_m|}\ge\frac14 .
\]
\end{theorem}

The qualitative approximation assertions already follow from Theorem~A and weak approximation. Splitting allows a local change of representative to $1$ in odd characteristic or to $0$ in characteristic two. Theorems~\ref{thm:odd-char} and~\ref{thm:char-two} give additional control over the parameters.

On $\mathbb P^1$ with $t_\infty=1/t$ at the usual infinity, Theorem~\ref{thm:odd-char} treats monic polynomials of degree $2m$ with prescribed values. In general the parameter has a fixed pole order while the conductor varies. After removing the trivial class, $\cC_m$ accounts for a positive limiting proportion of the extensions split at $S_0$ of conductor degree at most $2m\di$, by Theorem~\ref{thm:odd-char}, \eqref{eq:exact-count} and~\eqref{eq:single-count}. The weighting there gives the $1/4$ bound for distinct classes even when their numbers of representatives differ. In Theorem~\ref{thm:char-two} the entire conductor divisor is fixed at each level, and the union for fixed $\infty$ has density zero by conductor.

Theorem~\ref{thm:prescribed} removes the sign hypothesis and prescribes arbitrary local quadratic characters. Once the components at $\Sigma$ have been fixed, a discrete series place outside $\Sigma$ allows the remaining sign to be changed. If there is no such place, the sign is forced.
Corollary~\ref{cor:local-approx} gives the corresponding criterion for approximation balls of arbitrary radii. Whenever the criterion holds, the extensions with the prescribed approximation and a simple central zero have positive lower density by conductor.

For completeness, we also record the number-field counterpart of Theorem~\ref{thm:odd-char} and its reduction from~Friedberg--Hoffstein~\cite{FH95}.
\begin{proposition}[Number field case]\label{prop:number-field}
Let $F$ be a number field and let $\pi$ be an irreducible cuspidal automorphic representation of $\PGL_2(\A_F)$ with $\eps(1/2,\pi)=-1$. Let $\Sigma$ be a finite set  of places of $F$, and let $\delta_v>0$ for each $v\in\Sigma$. Then there are infinitely many distinct nontrivial square classes admitting representatives $\xi$ such that
\begin{enumerate}
\item[(i)] $|\xi-1|_v < \delta_v$ for every $v\in\Sigma$, and
\item[(ii)] $L'(1/2,\pi\otimes\eta_\xi)\neq 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
As a cuspidal representation of $\GL_2(\A_F)$ with trivial central character, $\pi$ is self-dual.
Take a finite set $T$ containing $\Sigma$, the archimedean and dyadic places, and all ramified places of $\pi$.
By weak approximation~\cite{Neu99}, prescribing squares on $T$ and a nonsquare at one further place gives a nontrivial quadratic character $\eta_0$ split at $T$.
Every quadratic character $\eta$ agreeing with $\eta_0$ on $T$ is trivial there, so Lemma~\ref{lem:root-number} gives $\eps(1/2,\pi\otimes\eta)=\eps(1/2,\pi)=-1$ for every such $\eta$.
Friedberg and Hoffstein~\cite[Theorem~B(2), p.~386]{FH95} allow any finite set of places and require this sign throughout the prescribed class. Their theorem gives infinitely many such $\eta$ with $r_\eta=1$. Here we use the completed standard $L$-function as in~\cite[(1.1)]{FH95}. Deleting finitely many local factors does not change the order, since the local factors of these unitary generic representations are regular and nonzero at the center.

Discard the trivial character if present. For each remaining $\eta=\eta_b$, local splitting gives $a_v\in F_v^\times$ with $ba_v^2=1$ at $v\in\Sigma$. By weak approximation choose $c\in F^\times$ close enough to the $a_v$ that $\xi=bc^2$ satisfies the required inequalities.
\end{proof}

\begin{remark}[The support and the sign]\label{rem:comparison}
For sign $-1$ the order $r_\eta$ is odd, so $r_\eta\ge 3-2\one_{\{r_\eta=1\}}$.
A Fej\'er kernel gives the limiting upper bound $\nu^{-1}+1/2$ for the mean order in Theorem~A when $0<\nu<1/2$. This is less than three for $\nu>2/5$. Section~\ref{sec:prelim} proves that $1/4$ is optimal for nonnegative one-level tests followed by this parity inequality in the available range.
For sign $+1$ one would need a bound below two, hence $\nu>2/3$, to force nonvanishing this way.

The support range comes from surjectivity of evaluation on Riemann--Roch spaces. Before inversion this gives cancellation of residue characters. In odd characteristic multiple zeros require a correction. For the single-pole family the cancellation must also hold under fixed additional congruences.
\end{remark}

\section{Preliminaries}\label{sec:prelim}
At $w\in |X|$ let $F_w$ be the completion, $\cO_w$ its valuation ring, $\fp_w$ the maximal ideal, $k_w$ the residue field and $\varpi_w$ a uniformizer.
For a divisor $D$ write $L(D)=H^0(X,\cO_X(D))$ and $\ell(D)=\dim_{\F_Q}L(D)$.
Riemann--Roch gives $\ell(D)=\deg D+1-g_X$ if $\deg D>2g_X-2$. We also use
\begin{equation}\label{eq:univ-ell}
 \ell(D)\le \max(0,\deg D+1).
\end{equation}
Indeed, if $\ell(D)>0$ we may replace $D$ by a linearly equivalent effective divisor. Removing one closed point $w$ at a time lowers the dimension by at most $\deg w$, and $\ell(0)=1$.

Global and local class field theory~\cite{AT09,Tat67} identify the nontrivial quadratic characters with separable quadratic extensions. Kummer theory for $p\ne2$ and Artin--Schreier theory for $p=2$ give the parameter groups used above~\cite[Ch.~VI, \S\S6, 8]{Lan02}, \cite[Propositions~3.7.3 and 3.7.8]{Sti09}. Addition in $F/\wp(F)$ and multiplication in $F^\times/(F^\times)^2$ both correspond to multiplication of characters. Local triviality is equivalent to splitting.

View $\pi$ as a representation of $\GL_2(\A_F)$ with trivial central character. Every quadratic twist is again cuspidal, unitary and self-dual. Write $c(\pi_w)$ for the local conductor exponent and $\ff(\pi)=\sum_w c(\pi_w)w$.
In local and global root numbers we often suppress the central argument $1/2$. For the representations here the root number is independent of the nontrivial additive character, since the central character is trivial.

\begin{lemma}[Root-number preservation]\label{lem:root-number}
Over either kind of global field, suppose that a quadratic Hecke character $\eta$ is trivial at every ramified place of $\pi$ and at every archimedean place. Then $\eps(\pi\otimes\eta)=\eps(\pi)$.
\end{lemma}
\begin{proof}
At every remaining place $w$, $\pi_w$ is an unramified principal series induced from $\mu,\mu^{-1}$. Twisting by a quadratic $\chi$ replaces these by $\mu\chi,(\mu\chi)^{-1}$. Multiplicativity~\cite[Proposition~3.5]{JL70} and Tate's local identity~\cite[(23.4.2)]{BH06} give
\[
  \eps(\pi_w\otimes\chi,\psi_w)
  =\eps(\mu\chi,\psi_w)\eps((\mu\chi)^{-1},\psi_w)
  =\mu(-1)\chi(-1).
\]
Thus the local ratio is $\chi(-1)$. Multiplying for $\chi=\eta_w$ gives $\eta(-1)=1$.
\end{proof}

\subsection*{Global degree and weights}
We return to function fields. Fix a prime $\ell\ne p$ and an isomorphism $\Qlbar\simeq\mathbb{C}$. Set $u=Q^{-s}$ and write $P_\eta(u)=L(s,\pi\otimes\eta)$ for the product over all places. For the rank-two correspondence and the Ramanujan--Petersson bound see Drinfeld~\cite{Dr77,Dr88}. We use Lafforgue's statement of the correspondence and compatibility with local factors~\cite[Theorem~VI.9]{Laf02} to identify it with the $L$-function of a rank-two irreducible sheaf $V_\eta$ with trivial determinant. Let $j:U\hookrightarrow X$ be an open set of lissity and put $\overline X=X\times_{\F_Q}\overline{\F}_Q$, with similar notation for $U$.

The geometric invariants of $V_\eta$ form an arithmetic subrepresentation. If nonzero, they would exhaust $V_\eta$ and force this irreducible representation of rank two to factor through a procyclic group, which is impossible over $\Qlbar$. The same holds for the dual.
Thus $H^0$ and $H^2$ of $j_*V_\eta$ on $\overline X$ vanish, the latter by duality.
The trace formula and the Grothendieck--Ogg--Shafarevich formula give a polynomial of degree
\begin{equation}\label{eq:L-degree}
 M_\eta=\dim H^1(\overline X,j_*V_\eta)
      =4g_X-4+\deg\ff(\pi\otimes\eta).
\end{equation}
The functional equation in the unitary normalization is
\begin{equation}\label{eq:func-eq}
 P_\eta(u)=\eps(\pi\otimes\eta)(Q^{1/2}u)^{M_\eta}
               P_\eta\bigl(1/(Qu)\bigr).
\end{equation}
See~\cite[Chapter~VI]{Laf02} and~\cite[Theorem~11.1]{JL70}.
The Riemann hypothesis for this standard $L$-function~\cite[Theorem~VI.10]{Laf02} gives
\begin{equation}\label{eq:root-prod}
 P_\eta(u)=\prod_{j=1}^{M_\eta}(1-e^{i\theta_{\eta,j}}Q^{1/2}u),
 \qquad -\pi<\theta_{\eta,j}\le\pi .
\end{equation}
At $w$ of degree $d$ the local factor is
$(1-\alpha_{w,\eta}u^d)^{-1}(1-\beta_{w,\eta}u^d)^{-1}$,
where missing parameters are zero. Temperedness gives
$|\alpha_{w,\eta}|,|\beta_{w,\eta}|\le1$.
At an unramified place both absolute values are one and the product is one. Omit $\eta$ from the subscripts for the untwisted representation.

The assumption on the central character is relevant here. For a self-dual cuspidal representation of $\GL_2$ with nontrivial quadratic central character, the corresponding irreducible rank-two sheaf has a symmetric invariant pairing. An alternating one would trivialize its determinant. A quadratic twist preserves the symmetric pairing, so Poincar\'e duality on $H^1(\overline X,j_*V_\eta)$ gives a perfect alternating pairing with values in $\Qlbar(-1)$. Frobenius divided by $Q^{1/2}$ is symplectic. Its eigenvalue $1$ therefore has even algebraic multiplicity, excluding a simple central zero in this case.
\begin{lemma}[Prime squares]\label{lem:prime-square}
Let $T$ be a nonempty finite set containing the ramified places of $\pi$ and let $U=X\setminus T$.
Write $\eta_{\rm const}$ for the nontrivial quadratic character of the constant field extension, with value $(-1)^{\deg w}$ on a uniformizer at $w$. Set $\delta_\pi=1$ if $\pi\simeq\pi\otimes\eta_{\rm const}$ and $\delta_\pi=0$ otherwise. For $d\ge1$,
\begin{equation}\label{eq:prime-square}
 \sum_{\substack{w\in|U|\\\deg w=d}}d(\alpha_w^2+\beta_w^2)
  =\bigl(\delta_\pi(-1)^d-1\bigr)Q^d+O_{\pi,X,T}(Q^{d/2}).
\end{equation}
\end{lemma}

\begin{proof}
The sheaf $\cF=\cF_\pi$ on $U$ is pure of weight zero and has determinant one. At $w$ the trace of geometric Frobenius on $V=\Sym^2\cF$ is $\alpha_w^2+1+\beta_w^2$.
The trace formula gives
\begin{equation}\label{eq:GL-trace}
 \sum_{x\in U(\F_{Q^d})}\Tr(\Frob_x\mid V)
   =\sum_{i=0}^2(-1)^i\Tr(\Frob_Q^d\mid H_c^i(\overline U,V)).
\end{equation}
Here $\Frob_x$ is relative to $\F_{Q^d}$.
The middle eigenvalue contributes $|U(\F_{Q^d})|=Q^d+O_{X,T}(Q^{d/2})$ on the left.
The other two eigenvalues contribute the sum in~\eqref{eq:prime-square}, up to an error bounded by
$2\sum_{e\le d/2}|X(\F_{Q^e})|\ll_X Q^{d/2}$ from proper divisors of $d$.

On the right $H_c^0=0$ because $U$ is affine, and the $H_c^1$ trace is $O_{\pi,X,T}(Q^{d/2})$ by Deligne~\cite[Theorem~3.3.1]{Del80}.
For $G=\pi_1(\overline U)$, Poincar\'e duality identifies $H_c^2$ with $((V^\vee)^G)^\vee(-1)$.
The restriction $\cF|_G$ is semisimple~\cite[Theorem~3.4.1(iii)]{Del80}, and $V$ is self-dual.
If $\cF|_G$ is irreducible then $\End(\cF)=\Qlbar\oplus V$ has a one-dimensional space of invariants by Schur's lemma. Hence $V^G=0$. A constant quadratic self-twist is impossible, since its intertwiner would commute with $G$ but anticommute with a lift of Frobenius.

Otherwise $\cF|_G$ is a sum of inverse characters $\psi,\psi^{-1}$.
These are distinct. If they coincided, $G$ would act by scalars, and an eigenline of a Frobenius lift would be arithmetically invariant.
By irreducibility a lift $\gamma$ exchanges the two lines, say $\gamma e_1=ae_2$, $\gamma e_2=be_1$.
The determinant gives $ab=-1$, so $\gamma$ acts by $-1$ on $V^G=\Qlbar e_1e_2$.
The degree-two cohomology trace is therefore $(-Q)^d$. Moreover, the map with matrix $\operatorname{diag}(1,-1)$ commutes with $G$ and anticommutes with $\gamma$, giving exactly the constant quadratic self-twist. Substitution in~\eqref{eq:GL-trace} proves the assertion.
\end{proof}

\subsection*{A finite explicit formula}
For $0<\nu<1$ put $h_\nu(t)=\nu^{-1}\max(1-|t|/\nu,0)$ and
\[
 c_n(\pi\otimes\eta)=
 \sum_{\deg w\mid n}\deg w\,
 \bigl(\alpha_{w,\eta}^{n/\deg w}+\beta_{w,\eta}^{n/\deg w}\bigr).
\]

\begin{lemma}[Fej\'er inequality]\label{lem:explicit}
If $\eps(\pi\otimes\eta)=-1$, then $r_\eta$ is odd, and $r_\eta=1$ if and only if $L'(1/2,\pi\otimes\eta)\ne0$.
For every integer $M\ge M_\eta$ one has
\begin{equation}\label{eq:explicit-ineq}
 r_\eta\le \frac1\nu-\frac2M\sum_{1\le n<\nu M}
            h_\nu(n/M)Q^{-n/2}c_n(\pi\otimes\eta).
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:func-eq}, $Q^{M_\eta(s-1/2)/2}L(s,\pi\otimes\eta)$ is odd about $s=1/2$. This gives the first assertion and $M_\eta\ge1$.

Write $H=\nu M=N+t$ with $N=\lfloor H\rfloor$ and $0\le t<1$, and put $S_j(\theta)=\sum_{0\le a<j}e^{ia\theta}$. Expanding two finite squares gives
\[
 F_M(\theta):=\frac{(1-t)|S_N(\theta)|^2+t|S_{N+1}(\theta)|^2}{H^2}
 =\frac{1}{\nu M}+\frac2M\sum_{1\le n<\nu M}h_\nu(n/M)\cos(n\theta).
\]
Thus $F_M\ge0$ and $F_M(0)=1+t(1-t)/H^2\ge1$.
Comparing logarithmic derivatives of~\eqref{eq:root-prod} and the Euler product gives
\[
 \sum_{j=1}^{M_\eta}\cos(n\theta_{\eta,j})=-Q^{-n/2}c_n(\pi\otimes\eta),
\]
since self-duality makes the coefficients real.
The sum of $F_M$ over the angles is at least $r_\eta$, and its constant term is $M_\eta/(\nu M)\le1/\nu$.
\end{proof}

\begin{lemma}[Reduction to first powers]\label{lem:reduce}
With $T$ as in Lemma~\ref{lem:prime-square} and under the hypotheses of Lemma~\ref{lem:explicit}, define
\[
 \mathcal P_{M,T}(\eta)=
 \sum_{\substack{w\notin T\\d=\deg w<\nu M}}
       d\,h_\nu(d/M)Q^{-d/2}(\alpha_{w,\eta}+\beta_{w,\eta}).
\]
Uniformly in $\eta$,
\[
 r_\eta\le \frac1\nu+\frac12-\frac2M\mathcal P_{M,T}(\eta)
       +O_{\pi,X,T,\nu}\left(\frac{\log(2M)}M\right).
\]
If $\eta$ is unramified outside $T$, the error is $O_{\pi,X,T,\nu}(1/M)$.
\end{lemma}

\begin{proof}
Write $n=k\deg w$ in~\eqref{eq:explicit-ineq}. The finitely many places of $T$ contribute $O(1/M)$ by geometric summation.
Since $\#\{w:\deg w=d\}\ll_X Q^d/d$, the total contribution $R_{\ge3}$ from $k\ge3$ satisfies
\[
 |R_{\ge3}|\ll\frac1M\sum_{d\ge1}\sum_{k\ge3}Q^{(1-k/2)d}\ll\frac1M .
\]
For $k=2$ and $w\notin T$, the square trace is unchanged at places where $\eta$ is unramified, and is zero otherwise.
Write $R$ for the set of ramified places of $\eta$ outside $T$. Since each such twist of an unramified principal series has conductor exponent $2c(\eta_w)\ge2$, \eqref{eq:L-degree} implies $\sum_{w\in R}\deg w\le (M-4g_X+4)/2$.
Splitting at degree $\log_Q M$ gives
\[
 \frac1M\sum_{w\in R}(\deg w)Q^{-\deg w}
 \ll_X\frac{\log(2M)}{M}+\frac1{M^2}\sum_{w\in R}\deg w
 \ll_X\frac{\log(2M)}M.
\]
We may therefore use the full sum in~\eqref{eq:prime-square}.
Its contribution, including the minus sign in~\eqref{eq:explicit-ineq}, is
\[
 \frac2M\sum_{d\ge1}h_\nu(2d/M)\bigl(1-\delta_\pi(-1)^d\bigr)+O(1/M).
\]
The alternating sum before multiplication by $2/M$ is bounded by $h_\nu(0)$.
The other sum, multiplied by $2/M$, is a right-endpoint sum bounded by $\int_0^\infty h_\nu(t)\,dt=1/2$. This proves both estimates.
\end{proof}

We will average this lemma with $M=M_m\to\infty$.
Consider probability measures on sign $-1$ twists with $M_\eta\le M_m$. If $\E_m\mathcal P_{M_m,T}=o(M_m)$ for fixed values of $\nu$ arbitrarily close to $1/2$ from below, then
\begin{equation}\label{eq:rank-to-density}
 \limsup_{m\to\infty}\E_m r_\eta\le\frac52,\qquad
 \liminf_{m\to\infty}\Pr_m(r_\eta=1)\ge\frac14 .
\end{equation}
Indeed, first take the upper limit in $m$ and then let $\nu$ tend to $1/2$ from below. The second assertion follows from $r_\eta\ge3-2\one_{\{r_\eta=1\}}$.

\subsection*{The range of the one-level argument}
For a sequence $u=(u_d)$ with $|u_d|\le1$, write $\mathcal P_{M,T}(\eta;u)$ for the sum in Lemma~\ref{lem:reduce} with $h_\nu(d/M)$ replaced by $u_d$. We will use the two bounds
\begin{equation}\label{eq:test-hyp}
 \sup_{|u_d|\le1}\bigl|\E\mathcal P_{M,T}(\eta;u)\bigr|=O_\nu(1),
 \qquad \E(M-M_\eta)=O(1)
\end{equation}
for each fixed $0<\nu<1/2$, suppressing dependence on fixed family data. They hold for the uniform measure in Theorem~A by Lemma~\ref{lem:exact-primes} below and the equality $M_\eta=M$ there. For the parameter averages of Lemma~\ref{lem:jets} and Theorem~\ref{thm:char-two}, see Section~\ref{sec:single}.

Under~\eqref{eq:test-hyp}, replace the kernel of Lemma~\ref{lem:explicit} by a nonnegative trigonometric polynomial $P(\theta)=\sum_{|k|<\nu M}a_ke^{ik\theta}$ with $P(0)=1$. By symmetry we can take $P$ even, and $|a_k|\le a_0$. The resulting upper bound for the mean order is
\[
\begin{aligned}
 &M a_0+2\sum_{d\ge1}a_{2d}\bigl(1-\delta_\pi(-1)^d\bigr)
       +O(a_0\log(2M))\\
 &\quad=(M-1+\delta_\pi)a_0+\tfrac12(1+P(\pi))
                  -\delta_\pi P(\pi/2)+O(a_0\log(2M)),
\end{aligned}
\]
where missing coefficients are zero. Indeed, \eqref{eq:test-hyp} with $u_d=a_d/a_0$ bounds the first powers outside $T$ by $O(a_0)$ after averaging. The constant term is $Ma_0+O(a_0)$, and the remaining estimates in Lemma~\ref{lem:reduce} hold with $a_0$ in place of $O_\nu(1/M)$.

For $K=4\lceil\nu M/4\rceil$, discrete orthogonality and positivity give
\[
 K a_0=\sum_{j=0}^{K-1}P(2\pi j/K)
       \ge 1+P(\pi)+2P(\pi/2).
\]
Since $(M-O(\log(2M)))/K=\nu^{-1}+o(1)$, the resulting bound on the mean order is at least $\nu^{-1}+1/2-o(1)$, even when $\delta_\pi=1$. The kernel $F_M/F_M(0)$ attains this asymptotically, since its values at $\pi$ and $\pi/2$ are $O_\nu(M^{-2})$. Thus optimizing the test and then taking $\nu\uparrow1/2$ gives $5/2$ for the order bound and $1/4$ for the proportion by this parity argument. This calculation places no upper bound on the actual proportion of simple zeros.

The largest evaluation spaces used here have dimension $M/2+O(1)$. For $\nu>1/2$ some residue fields in range have larger dimension. In odd characteristic, once $d$ exceeds the divisor degree, evaluation is injective. Completing the quadratic character sum on its affine image by additive orthogonality gives a bound $Q^{d/2}$ by the Gauss sum formula. Dividing by the family size and summing over degree-$d$ places gives only $O(Q^{d-M/2})$ before normalization. This route would require cancellation across places.

\section{Proof of Theorem~A}\label{sec:exact}

In this section, we prove Theorem~A. First consider an arbitrary finite set $S$ of places of $F$.

\subsection{Part I of Theorem~A}
In odd characteristic $\ff(\eta_f)$ is the reduced divisor of the places where $\ord_w f$ is odd~\cite[Proposition~3.7.3]{Sti09}. Its degree is even since $\deg\divisor(f)=0$. For a unit, local splitting is equivalent to having square residue.

Suppose $p=2$. At a place $w$ where $\alpha$ is integral the equation $y^2+y=\alpha$ defines an unramified algebra, with
\begin{equation}\label{eq:AS-frob}
 \eta_{\alpha,w}(\varpi_w)=(-1)^{\Tr_{k_w/\F_2}(\alpha(w))}.
\end{equation}
A local change by $\wp(z)$ can lower any even pole order since the residue field is perfect. Iteration leaves an integral element or an odd pole. A pole of order $2j-1$ gives a totally ramified extension~\cite[Proposition~3.7.8]{Sti09}. With normalized valuation there, $\ord_E y=-(2j-1)$ and $\ord_E\varpi_w=2$, so $\tau=\varpi_w^{1-j}y^{-1}$ is a uniformizer. The nontrivial automorphism $\sigma$ sends $y$ to $y+1$, whence
\[
 \sigma(\tau)-\tau=\varpi_w^{1-j}/\alpha,\qquad
 \ord_E(\sigma(\tau)-\tau)=2j.
\]
Thus the lower break is $2j-1$ and the conductor exponent is $2j$~\cite[Ch.~IV, \S1 and Ch.~VI, \S2]{Ser79}. In particular the conductor is twice an effective divisor.

Let $\mathcal D_S(j)$ denote the set of effective divisors of degree $j$ disjoint from $S$, and put $N_S(j)=|\mathcal D_S(j)|$. By F.~K.~Schmidt's theorem~\cite[Corollary~5.1.11]{Sti09}, $F$ has a divisor of degree one. Translation therefore gives $h_F$ divisor classes in every degree. For large $j$, Riemann--Roch gives $N_\varnothing(j)=h_F(Q^{j+1-g_X}-1)/(Q-1)$ by counting sections up to scalars. Excluding $S$ by inclusion-exclusion yields
\[
 N_S(j)\sim\gamma_S Q^j,\qquad
 \gamma_S=\frac{h_F Q^{1-g_X}}{Q-1}\prod_{v\in S}(1-Q_v^{-1}).
\]

For a function $G$ of quadratic characters, let $H_m(G)$ be the sum of $G(\eta)$ over characters trivial at $S$ of conductor degree $2m$, including the identity when $m=0$. For $m>0$ these characters correspond to $\mathcal H_S(m)$. Put
\[
 U_m(G)=\sum_{j=0}^m N_S(j)H_{m-j}(G).
\]
Thus $U_m$ counts each character together with an extra divisor $J$ disjoint from $S$ such that $\deg\ff(\eta)+2\deg J=2m$. With $\mu(J)$ the divisor M\"obius function, inversion gives
\begin{equation}\label{eq:common-inversion}
 H_n(G)=\sum_{j=0}^n\ \sum_{J\in\mathcal D_S(j)}\mu(J)\,U_{n-j}(G).
\end{equation}
Indeed, for any effective divisor $D$, the sum of $\mu(J)$ over $0\le J\le D$ is $\one_{\{D=0\}}$. We now realize $U_m$ by spaces of functions in each characteristic.

We first consider the odd characteristic case.
Choose one divisor $A$ in each class of degree $m$, with support disjoint from $S$ by weak approximation. It need not be effective. For each such $A$ let
\[
 \mathcal L_S(A)=\{0\ne f\in L(2A): f(v)\in(k_v^\times)^2\ \ (v\in S)\}.
\]
Then
\begin{equation}\label{eq:odd-model}
 U_m(G)=\frac{2}{Q-1}\sum_A\ \sum_{f\in\mathcal L_S(A)}G(\eta_f).
\end{equation}
In fact $R_f=\divisor(f)+2A$ is effective and decomposes uniquely as $\ff(\eta_f)+2J$ with $J$ effective and disjoint from $S$. Conversely, given a pair $(\eta_b,J)$ counted by $U_m$, the divisor $B=(\ff(\eta_b)-\divisor(b))/2+J$ has degree $m$ and class independent of $b$. Write $B=A+\divisor(h)$ for the chosen $A$. Then $f=bh^2$ has the required divisor and the prescribed square residues by local splitting. Sections for the same pair have quotient a square with divisor zero, hence a square in $\F_Q^\times$. This gives multiplicity $(Q-1)/2$. In particular, if $J=0$ and $m>0$, then $R_f$ is reduced of positive degree, so $f$ has odd valuation somewhere and defines a quadratic field.

For large $m$ the values at $S$ are jointly uniform on $L(2A)$ by Riemann--Roch. Removing $f=0$ costs at most one section per class. Consequently
\begin{equation}\label{eq:common-size}
 U_m(1)\sim \frac{2h_F Q^{2m+1-g_X}}{Q-1}
             \prod_{v\in S}\frac{1-Q_v^{-1}}2
          =2^{1-|S|}\gamma_S Q^{2m}.
\end{equation}

Next we consider the characteristic two case.
For $D\in\mathcal D_S(m)$ let $\mathcal X(D)$ consist of all quadratic characters trivial at $S$ with $\ff(\eta)\le2D$. Writing $D=\ff(\eta)/2+J$ gives a bijection of pairs $(\eta,J)$ with pairs $(D,\eta)$, so
\begin{equation}\label{eq:even-model}
 U_m(G)=\sum_{D\in\mathcal D_S(m)}\ \sum_{\eta\in\mathcal X(D)}G(\eta).
\end{equation}
Fix $E_0=\sum_{v\in S}s_v v$ with $s_v\ge1$ and write $e_0=\deg E_0$. These integers constrain representatives only. One may take all $s_v=1$ here, but the general form will also serve for approximation in Section~\ref{sec:single}. We claim that for $m-e_0>2g_X-2$,
\begin{equation}\label{eq:AS-full}
 \mathcal X(D)=\{\eta_\alpha:\alpha\in L(2D-E_0)\},
 \qquad |\mathcal X(D)|=2^{1-|S|}Q^m.
\end{equation}

The local calculation gives one inclusion, since a pole of order at most $2j$ reduces to one of order at most $2j-1$ or disappears. At $S$ we use $\fp_v\subset\wp(F_v)$ by Hensel's lemma. Conversely let $\eta_\beta\in\mathcal X(D)$ and put $\cO_v(B)=\fp_v^{-\ord_v B}$ for a divisor $B$. By local reduction and splitting choose $z_v\in F_v$, zero almost everywhere, with $\beta+\wp(z_v)\in\cO_v(2D-E_0)$. Take an effective divisor $P$ large enough that $z_v\in\cO_v(D+P)$ everywhere. The map
\[
 L(D+P)\longrightarrow\bigoplus_v\cO_v(D+P)/\cO_v(D-E_0)
\]
is onto by Riemann--Roch since its kernel is $L(D-E_0)$. A lift $z$ of the local classes satisfies $\wp(z-z_v)\in\cO_v(2D-E_0)$ everywhere, giving $\beta+\wp(z)\in L(2D-E_0)$.

Every pole doubles in order under $\wp$, and at most one of $z,z+1$ can vanish at a place where $z$ is integral. Thus
\[
 \wp^{-1}(L(2D-E_0))=\{z\in L(D):z\bmod\fp_v^{s_v}\in\F_2\ \ (v\in S)\}.
\]
By Riemann--Roch the reduction map from $L(D)$ is onto the product of the residue rings, with kernel $L(D-E_0)$. Allowing two residues per place and dividing by $|\ker\wp|=2$ gives the common fiber size
\begin{equation}\label{eq:AS-fiber}
 |L(2D-E_0)\cap\wp(F)|=2^{|S|-1}Q^{m-e_0+1-g_X}.
\end{equation}
Division proves~\eqref{eq:AS-full}, including $S=\varnothing$. Also $|\mathcal X(D)|\ll_{X,S}Q^m$ for all $D$, by taking $s_v=1$ and bounding the finitely many remaining sets by those for larger divisors. Equations~\eqref{eq:even-model} and~\eqref{eq:AS-full} give~\eqref{eq:common-size} in characteristic two as well.

Now we begin to prove Theorem~A.
\begin{proof}[Proof of \eqref{eq:exact-count} of Theorem~A]
By~\eqref{eq:common-size}, $U_m(1)\ll Q^{2m}$ for all $m\ge0$. Thus $Q^{-2n}N_S(j)U_{n-j}(1)\ll Q^{-j}$, and dominated convergence in~\eqref{eq:common-inversion} gives
\[
 \lim_{n\to\infty} Q^{-2n}H_n(1)
 =2^{1-|S|}\gamma_S\prod_{w\notin S}(1-Q_w^{-2})
 =C_{X,S}.
\]
This proves~\eqref{eq:exact-count}.
\end{proof}

For the cumulative count in characteristic two without splitting conditions see also Lagemann~\cite[Theorem~1.2 and Addendum~1.3]{Lag12}.

\subsection{Part II of Theorem~A}
Assume now that $S$ contains the ramified places of $\pi$ and $\eps(1/2, \pi)=-1$. Each character trivial at $S$ preserves the sign by Lemma~\ref{lem:root-number}. Away from $S$ the two inducing characters of $\pi_w$ are unramified, so the twisted conductor exponent is $2c(\eta_w)$. By~\eqref{eq:L-degree},
\begin{equation}\label{eq:split-degree}
 M_\eta=M(\pi)+2\deg\ff(\eta),\qquad M(\pi)=4g_X-4+\deg\ff(\pi).
\end{equation}

\begin{lemma}\label{lem:exact-primes}
Fix $0<\nu<1/2$ and a nonempty finite $T\supseteq S$. Put $M=M(\pi)+4n$. Then $G(\eta)=\mathcal P_{M,T}(\eta;u)$ satisfies $|H_n(G)|\ll_{\pi,X,T,\nu} H_n(1)$ as $n\to\infty$, uniformly in $|u_d|\le1$.
\end{lemma}

\begin{proof}
Keep $M$ and $G$ fixed throughout~\eqref{eq:common-inversion}. Choose $0<\rho<1-2\nu$. First let $j\le\rho n$ and $m=n-j$. For every $d<\nu M$ we have
\[
 2m-d\ge (2-2\rho-4\nu)n-O_\pi(1)\longrightarrow\infty .
\]
We show that $|U_m(G)|\ll U_m(1)$ uniformly in this range.

In odd characteristic fix $A$ in~\eqref{eq:odd-model}. For $w\notin T$ of degree $d<\nu M$ put $f_w=\varpi_w^{2\ord_w A}f$. On $L(2A)$ the residue of $f_w$ is jointly uniform with the values at $S$, since the kernel is $L(2A-w-\sum_{v\in S}v)$ and Riemann--Roch applies. Let $\chi_w$ be the nontrivial quadratic character of $k_w^\times$, extended by zero. Its mean on the residues of $f_w$ over $\mathcal L_S(A)$ is zero, even when $S=\varnothing$, as the omitted zero section contributes zero. The local square factor does not change the twist, and
\begin{equation}\label{eq:prime-residue}
 \alpha_{w,\eta_f}+\beta_{w,\eta_f}
  =(\alpha_w+\beta_w)\chi_w(f_w\bmod\fp_w)
      +O(\one_{\{\ord_w f_w\ge2\}}).
\end{equation}
Indeed, for a simple zero the twist is ramified and the residue character and the trace both vanish. The exceptional sections lie in $L(2A-2w)$, so their proportion is $\ll_{X,S}Q^{-2d}$ by~\eqref{eq:univ-ell} for $d\le m$, and is zero for $d>m$.

In characteristic two fix $D$ in~\eqref{eq:even-model} and take $s_v=1$ on $S$. At $w\notin T\cup\supp D$ of degree $d<\nu M$, evaluation on $L(2D-E_0)$ is onto by the same degree inequality. The common fiber size and~\eqref{eq:AS-frob} give mean trace zero. At $w\mid D$ the trace vanishes unless $\eta$ is unramified there, which implies $\eta\in\mathcal X(D-w)$. The proportion is $\ll_{X,S}Q^{-d}$ by~\eqref{eq:AS-full} and the uniform bound following~\eqref{eq:AS-fiber}.

Thus in either case the mean trace at $w\notin T$ of degree $d<\nu M$ has absolute value $\ll Q^{-d}$. The degree-$d$ place bound gives $|U_m(G)|/U_m(1)\ll\sum_{d\ge1}Q^d Q^{-d/2}Q^{-d}\ll1$.

For $j>\rho n$ we use an individual estimate. For each character in~\eqref{eq:common-inversion}, $M_\eta\le M$ by~\eqref{eq:split-degree}. The cosine identity in Lemma~\ref{lem:explicit} gives $Q^{-d/2}|c_d(\pi\otimes\eta)|\le M$. After normalization, the proper prime powers contribute
$O_X(Q^{-d/2}\sum_{e\le d/2}Q^e)=O_X(1)$
at each degree, and deleting the fixed places of $T$ costs $O_T(1)$. Summing over $d<\nu M$ gives $|G(\eta)|\ll M^2$. Therefore
\[
 \frac{|H_n(G)|}{Q^{2n}}
 \ll \sum_{j\le\rho n}Q^{-j}+M^2\sum_{j>\rho n}Q^{-j}\ll1
\]
by the same absolute counts as above. Now use~\eqref{eq:exact-count}.
\end{proof}

Now we can complete the proof of Theorem~A.
\begin{proof}[Proof of \eqref{eq:exact-rank} of Theorem~A]
All members of $\mathcal H_S(n)$ have $M_\eta=M$ by~\eqref{eq:split-degree}. Taking $u_d=\nu h_\nu(d/M)$ in Lemma~\ref{lem:exact-primes} gives $\E\mathcal P_{M,T}=O_\nu(1)$. This proves~\eqref{eq:exact-rank} by~\eqref{eq:rank-to-density}, completing Theorem~A.
\end{proof}

\begin{corollary}[Positive proportion by conductor degree]\label{cor:conductor}
In any characteristic let $\mathcal E(N)$ consist of all separable quadratic extensions of $F$ up to $F$-isomorphism with character conductor degree at most $N$. Under the sign and splitting hypotheses of Theorem~A,
\[
 \liminf_{N\to\infty}
 \frac{\#\{E\in\mathcal E(N): E\text{ splits at }S,\ r_{\eta_{E/F}}=1\}}
      {\#\mathcal E(N)}
 \ge \frac14 \prod_{v\in S}\frac{1}{2(1+Q_v^{-1})}>0 .
\]
In particular the numerator and denominator are both $\asymp Q^N$.
\end{corollary}

\begin{proof}
All conductor degrees are even. Summing~\eqref{eq:exact-count} up to $\lfloor N/2\rfloor$ gives limiting split proportion $C_{X,S}/C_{X,\varnothing}$. Apply~\eqref{eq:exact-rank} at all sufficiently large levels, since any fixed initial segment has negligible weight.
\end{proof}

\section{Proofs of  Theorem~\ref{thm:odd-char} and Theorem~\ref{thm:char-two}}\label{sec:single}
In this section, we prove Theorem~\ref{thm:odd-char} and Theorem~\ref{thm:char-two}.
\subsection{Proof of Theorem~\ref{thm:odd-char} }

We first consider Theorem~\ref{thm:odd-char}. Suppose $p\ne2$ and $\eps(1/2, \pi)=-1$. Put
\[
 S_0=S\cup\{\infty\},\qquad E_0=\sum_{v\in S_0\setminus\{\infty\}}v,\qquad
 e_0=\deg E_0.
\]
Our family consists of the functions $f\in L(2m\cdot\infty)$ satisfying
\[
 t_\infty^{2m}f\equiv1\pmod{\fp_\infty},\qquad
 f(v)=1\quad(v\in S_0\setminus\{\infty\}).
\]
Call it $\cA_m$. The joint evaluation map has kernel $W_m=L((2m-1)\cdot\infty-E_0)$.
For $(2m-1)\di-e_0>2g_X-2$ the kernel has codimension $\di+e_0$ by Riemann--Roch, so the map is onto. In particular $\cA_m$ is a translate of $W_m$ and
\begin{equation}\label{eq:single-count}
 |\cA_m|=Q^{(2m-1)\di-e_0+1-g_X}.
\end{equation}
Hensel's lemma gives $1+\fp_v\subset(F_v^\times)^2$.
Thus every $f\in\cA_m$ is a local square at $S_0$, including at $\infty$ because the pole order is even. By Lemma~\ref{lem:root-number} all the twists have sign $-1$.

Write uniquely
\[
 \divisor(f)=\Do(f)+2\De(f)-2m\cdot\infty ,
\]
where $\Do(f)$ is reduced and both effective divisors are supported outside $S_0$. At a zero of order $b$ their multiplicities are $b\bmod 2$ and $\lfloor b/2\rfloor$. Thus $\ff(\eta_f)=\Do(f)$ and~\eqref{eq:split-degree} gives
\[
 M_{\eta_f}=M(\pi)+2\deg\Do(f)
  =M_m-4\deg\De(f),\qquad M_m=M(\pi)+4m\di.
\]

For a fixed effective divisor $J=\sum_{v\notin S_0}j_v v$ put
\[
 \cA_m(b)=\{f\in\cA_m:f\equiv b_v\bmod\fp_v^{j_v}\ (v\in\supp J)\},
 \qquad b_v\in\cO_v/\fp_v^{j_v}.
\]
For large $m$ the reduction map on $W_m$ is onto, since its kernel $L((2m-1)\cdot\infty-E_0-J)$ has codimension $\deg J$. Every fiber has size $|\cA_m|Q^{-\deg J}$.

\begin{lemma}\label{lem:jets}
For every fixed $J$, including $J=0$, we have
\[
  \liminf_{m\to\infty}
  \min_b\frac{\#\{f\in\cA_m(b): r_f=1\}}{|\cA_m(b)|}
  \ge \frac14 .
\]
\end{lemma}
\begin{proof}
Put $T=S_0\cup\supp J$ and fix $0<\nu<1/2$. For $w\notin T$ of degree $n<\nu M_m$ we have $\deg((2m-1)\cdot\infty-E_0-J-w)\ge(2-4\nu)m\di-O_{\pi,S_0,J}(1)$. Thus for large $m$ the value $f(w)$ is uniform on every fiber. In~\eqref{eq:prime-residue} we have $f_w=f$, so the residue character has mean zero.
For later use we record the following bound on the full parameter space. For $v\notin S_0$ and $j\ge1$,
\begin{equation}\label{eq:valuation}
 \Pr_{\cA_m}(\ord_v f\ge2j)\ll_{X,S_0} Q^{-2j\deg v}.
\end{equation}
Indeed, the event is impossible for $j\deg v>m\di$. Otherwise its elements lie in $L(2m\cdot\infty-2jv)$, of cardinality at most $Q^{2m\di-2j\deg v+1}$ by~\eqref{eq:univ-ell}.
Restricting to $\cA_m(b)$ increases the bound by at most the fixed factor $Q^{\deg J}$.
By~\eqref{eq:prime-residue} and the degree-$n$ place count, uniformly in $b$ and $|u_n|\le1$,
\[
 \left|\E_{\cA_m(b)}\mathcal P_{M_m,T}(\eta_f;u)\right|
 \ll_{\pi,X,S_0,J,\nu}\sum_{n\ge1} Q^n Q^{-n/2} Q^{-2n}\ll 1.
\]
Take $u_n=\nu h_\nu(n/M_m)$ and apply~\eqref{eq:rank-to-density}. There are finitely many residue choices for fixed $J$.
\end{proof}

Let $\cC_m$ be the image of $\cA_m$ in $F^\times/(F^\times)^2$.
For an effective divisor $D$ supported outside $S_0$ define
\[
 t(D)=\frac12\#\{h\in L(D): h(v)^2=1\text{ for every }v\in S_0\}.
\]
The fiber of the class of $f$ has exactly $t(\De(f))$ elements.
Indeed, for $v\notin S_0$ the condition $\ord_v(fh^2)\ge0$ is precisely
$\ord_v h\ge-\lfloor\ord_v f/2\rfloor$.
At $S_0$ the function $h$ must be a unit to preserve the nonzero values away from $\infty$ and the exact pole order at $\infty$. The value and leading coefficient conditions then give $h(v)^2=1$. The only repetitions are $h$ and $-h$.

Write $\E_m$ for uniform expectation on $\cA_m$, and set
\[
 D(f)=\De(f),\qquad w(f)=t(D(f))^{-1},\qquad I(f)=\one_{\{r_f=1\}} .
\]
Thus $0<w(f)\le1$. Each class has total weight one, so
\begin{equation}\label{eq:quotient}
 \frac{|\cC_m|}{|\cA_m|}=\E_m w,\qquad
 \frac{\#\{a\in\cC_m:r_a=1\}}{|\cC_m|}
       =\frac{\E_m(w I)}{\E_m w}.
\end{equation}

By~\eqref{eq:valuation} we have
\begin{equation}\label{eq:degree-tail}
 \E_m\deg D(f)
 =\sum_{v\notin S_0}\deg v\sum_{j\ge1}\Pr_m(\ord_v f\ge2j)
 \ll_{X,S_0}\sum_{n\ge1}\frac{Q^n}{Q^{2n}-1}<\infty.
\end{equation}
This also bounds $\E(M_m-M_{\eta_f})$ on each fixed congruence fiber, completing~\eqref{eq:test-hyp} for Lemma~\ref{lem:jets}. Since $t(D)\le Q^{\deg D+1}/2$, Jensen's inequality gives $\E_m w\ge (2/Q)Q^{-\E_m\deg D(f)}\gg_{X,S_0}1$.

Fix $B\ge1$ and put $J_B=2B\sum_{v\notin S_0,\,\deg v<B}v$. Truncate $D(f)$ to places of degree $<B$ and cap their multiplicities at $B$, obtaining $D_B(f)$. Then $w_B(f)=1/t(D_B(f))$ depends only on the residues modulo $J_B$ and equals $w(f)$ when $\deg D(f)<B$. Hence
\begin{equation}\label{eq:weight-approx}
 \E_m|w-w_B|\le\Pr_m(\deg D(f)\ge B)\ll_{X,S_0} B^{-1}.
\end{equation}
For fixed $B$ the residue fibers eventually have equal size. Thus $\E_m w_B$ is eventually constant, and~\eqref{eq:weight-approx} gives
\[
 \E_m w\longrightarrow\kappa
   =\lim_{B\to\infty}\lim_{m\to\infty}\E_m w_B>0.
\]
Once $S_0$ and the normalization are fixed, $\kappa$ is independent of $\pi$. Applying Lemma~\ref{lem:jets} on each fiber modulo $J_B$ gives $\liminf_m\E_m[w_B(I-1/4)]\ge0$. Since $I$ is bounded, \eqref{eq:weight-approx} permits $B\to\infty$ and gives $\liminf_m\E_m[w(I-1/4)]\ge0$. Use~\eqref{eq:quotient} for the assertion about classes and Lemma~\ref{lem:jets} with $J=0$ for parameters.

For each nontrivial $a\in\cC_m$ with $r_a=1$, choose $f\in\cA_m$ representing $a$ and solve $fu_v^2=1$ at $v\in\Sigma$. Weak approximation~\cite[Theorem~1.3.1]{Sti09} gives $c\in F^\times$ close enough to all $u_v$ that $\xi=fc^2$ satisfies $|\xi-1|_v<\delta_v$ throughout $\Sigma$. This proves Theorem~\ref{thm:odd-char}.

\subsection{Proof of Theorem~\ref{thm:char-two}}

We next prove Theorem~\ref{thm:char-two}. Suppose $p=2$ and $\eps(1/2, \pi)=-1$.
For $v\in\Sigma$ choose $s_v\ge1$ with $Q_v^{-s_v}<\delta_v$, and take $s_v=1$ for $v\in S\setminus\Sigma$.
Put $E_0=\sum_{v\in S}s_v v$, $e_0=\deg E_0$ and choose $\infty\notin S$.
Define
\[
 \cA_m=\{\alpha\in L((2m+1)\cdot\infty-E_0):
              t_\infty^{2m+1}\alpha\equiv1\bmod\fp_\infty\},
 \qquad W_m=L(2m\cdot\infty-E_0).
\]
For $2m\di-e_0>2g_X-2$ the leading coefficient map is onto by Riemann--Roch. Thus $\cA_m$ is a translate of $W_m$ of size $Q^{2m\di-e_0+1-g_X}$.
Every $\alpha\in\cA_m$ satisfies the required inequalities, and $\eta_\alpha$ splits at $S$ since $\fp_v\subset\wp(F_v)$. Thus all twists have sign $-1$. The pole has odd order $2m+1$, so by Section~\ref{sec:exact} and~\eqref{eq:split-degree},
\[
 \ff(\eta_\alpha)=(2m+2)\cdot\infty,\qquad
 M_{\eta_\alpha}=M_m=M(\pi)+(4m+4)\di.
\]
Distinct levels therefore give distinct extensions.

The fiber through $\alpha$ is $\alpha+(W_m\cap\wp(F))$. Taking $D=m\cdot\infty$ in~\eqref{eq:AS-fiber} gives, for $m\di-e_0>2g_X-2$,
\[
 |\overline{\cA}_m|=\frac{|\cA_m|}{2^{|S|-1}Q^{m\di-e_0+1-g_X}}
       =2^{1-|S|}Q^{m\di}.
\]

Take $T=S\cup\{\infty\}$ and fix $0<\nu<1/2$. For $w\notin T$ with $\deg w<\nu M_m$ we have
\[
 \deg(2m\cdot\infty-E_0-w)\ge(2-4\nu)m\di-O_{\pi,S,\infty,E_0}(1)>2g_X-2
\]
for large $m$. Thus $W_m\to k_w$ is onto. The nonzero trace map $k_w\to\F_2$ and~\eqref{eq:AS-frob} give mean trace zero at every such $w$. Hence all weighted first-power averages in~\eqref{eq:test-hyp} vanish, both on $\cA_m$ and, by equal fiber size, on $\overline{\cA}_m$. Equation~\eqref{eq:rank-to-density} proves Theorem~\ref{thm:char-two}.
For fixed $\infty$ these families contribute $O(Q^{N/2})$ extensions of conductor degree at most $N$, by summing their sizes over $(2m+2)\di\le N$. Their proportion among all such extensions is $O(Q^{-N/2})$ by~\eqref{eq:exact-count}.

\section{Prescribed local characters and approximation}\label{sec:prescribed}

We now allow either sign for $\pi$. For a quadratic character $\chi$ at $w$ define
\begin{equation}\label{eq:local-defect}
 \Delta_w(\pi_w,\chi)=
 \frac{\eps(1/2, \pi_w\otimes\chi)}{\eps(1/2, \pi_w)}\,\chi(-1)\in\{\pm1\}.
\end{equation}
Both root numbers are signs by self-duality and triviality of the central characters.
For every global quadratic character $\eta$,
\begin{equation}\label{eq:global-defect-prod}
 \eps(1/2, \pi\otimes\eta)=\eps(1/2, \pi)\prod_w\Delta_w(\pi_w,\eta_w),
\end{equation}
because $\eta(-1)=1$. Only ramified places of $\pi$ can contribute a nontrivial factor by the computation in Lemma~\ref{lem:root-number}.

\begin{lemma}[Local dichotomy]\label{lem:local-dichotomy}
Let $K$ be a non-archimedean local field and let $\tau$ be an irreducible generic unitary representation of $\PGL_2(K)$. Denote the expression in~\eqref{eq:local-defect} by $\Delta_K(\tau,\chi)$.
\begin{enumerate}
\item[\rm(a)] For principal and complementary series, $\Delta_K(\tau,\chi)=1$ for all quadratic $\chi$.
\item[\rm(b)] For a discrete series there is a nontrivial quadratic $\chi$ with $\Delta_K(\tau,\chi)=-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a principal series with inducing characters $\mu,\mu^{-1}$ the computation in Lemma~\ref{lem:root-number} works for arbitrary $\mu$, proving (a).
In characteristic zero the discrete series assertion is the nonemptiness of $X_\tau^-$ in Anandavardhanan--Prasad~\cite[Proposition~10.2, p.~984]{AP13}, following Waldspurger~\cite{Wal91}. Indeed, their condition is exactly
\[
  \eps(\tau\otimes\chi)=-\chi(-1)\eps(\tau).
\]
For the extension $L/K$ attached to a nontrivial $\chi$, the Tunnell--Saito criterion~\cite{Sai93,Tun83} identifies this condition with the existence of an $L^\times$-fixed vector in the Jacquet--Langlands transfer of $\tau$ to the division algebra. Take $\alpha=1$ in~\cite[Proposition~10.3(iii), p.~984]{AP13} and use compactness of $L^\times/K^\times$.
We now treat positive characteristic. In characteristic two $\chi(-1)=1$ identically.

If $\tau=\mathrm{St}\otimes\theta$ with $\theta^2=1$, the untwisted Steinberg root number is $-1$. For any nontrivial quadratic $\chi$,
$\eps(\mathrm{St}\otimes\chi)=\chi(-1)$.
For the unramified quadratic this follows from $-\chi(\varpi_K)=1$.
For ramified $\chi$ the inertia invariants vanish, so there is no monodromy correction. The opposite shifts cancel, giving
\[
 \eps(\mathrm{St}\otimes\chi,\psi)
   =\eps(\chi|\cdot|^{1/2},\psi)\eps(\chi|\cdot|^{-1/2},\psi)
   =\eps(\chi,\psi)^2=\chi(-1)
\]
for any nontrivial additive character $\psi$~\cite{JL70,BH06,Tat79}.
Take $\chi$ unramified nontrivial if $\theta=1$, and take $\chi=\theta$ otherwise.

Suppose henceforth that $\tau$ is supercuspidal and $K$ has characteristic $p>0$. Put $c=c(\tau)\ge2$.
For a supercuspidal $\tau$ of trivial central character over any non-archimedean local field, we have the stability bound
\begin{equation}\label{eq:stability}
 c(\chi)\ge2c\quad\Longrightarrow\quad
 \eps(\tau\otimes\chi,\psi)=\eps(\chi,\psi)^2=\chi(-1)
 \quad(\chi^2=1).
\end{equation}
In the notation of Bushnell--Henniart~\cite[\S24.3 and (25.2.3)]{BH06}, changing the additive character from level one to level zero gives $c=2\ell(\tau)+2$.
Thus $\ell(\chi)=c(\chi)-1\ge 2c-1>2\ell(\tau)$.
The Stability Theorem~\cite[\S25.7]{BH06} applies. Its central-character factor is one and the remaining factor is $\eps(\chi\circ\det,\psi)=\eps(\chi,\psi)^2$ by~\cite[\S25.6]{BH06}. Tate duality gives~\eqref{eq:stability}.

If $p=2$ and $\eps(\tau)=-1$, choose an Artin--Schreier character associated with $\varpi_K^{-(2r+1)}$ for $2r+2\ge2c$.
Its conductor exponent is $2r+2$ by the local calculation in Section~\ref{sec:exact}. Equation~\eqref{eq:stability} gives $\Delta_K(\tau,\chi)=-1$.

It remains to consider $p\ne2$, or $p=2$ and $\eps(\tau)=1$.
Set $e=2c+2$, let $K_0/\Q_p$ be unramified with the residue field of $K$, and take
$K'=K_0(p^{1/(e+1)})$.
The rings of integers modulo the $(e+1)$st powers of their maximal ideals in $K$ and $K'$ are isomorphic, both being truncated polynomial rings over the common residue field.
The resulting isomorphism of Deligne triples of length $e$ identifies
\[
 W_K/I_K^e\simeq W_{K'}/I_{K'}^e
\]
up to inner automorphism, compatibly with the upper ramification filtration.
Here $W$ denotes a Weil group and $I^e$ the upper numbering subgroup.
Under this identification corresponding smooth representations have the same Artin conductor and the same root number for corresponding additive characters.
The induced isomorphism on multiplicative groups modulo principal units of level $e$ agrees with local reciprocity.
See Deligne~\cite[\S\S3.4--3.5, 3.6.1 and 3.7.1]{Del84} and \v{C}esnavi\v{c}ius--Imai~\cite[Theorem~2.4, proof of Proposition~2.7, Remark~2.10, Proposition~2.11 and proof of Lemma~4.7]{CI16}.

By local Langlands~\cite{Kut80,BH06}, $\tau$ has an irreducible two-dimensional Weil parameter $\sigma$ of determinant one and conductor $c$.
Inertia invariants vanish by irreducibility, since otherwise $\sigma$ would factor through the cyclic unramified quotient.
Thus $\Sw(\sigma)=c-2$ and all upper breaks are $\le c-2<e$.
Transfer $\sigma$ through the displayed quotient to $\sigma'$ and let $\tau'$ be the associated supercuspidal representation over $K'$. Then $c(\tau')=c$ and $\eps(\tau')=\eps(\tau)$.

The characteristic-zero assertion yields a quadratic $\chi'$ with $\Delta_{K'}(\tau',\chi')=-1$.
We must check that this character is visible in the same quotient.
If $p\ne2$ then $c(\chi')\le1$. If $p=2$ then $\eps(\tau')=1$, and $c(\chi')\ge2c$ would imply $\Delta_{K'}(\tau',\chi')=1$ by~\eqref{eq:stability}.
In either case $c(\chi')<e$, so $\chi'$ transfers to a nontrivial quadratic character $\chi$ of $K^\times$.
The truncated unit groups identify the classes of $-1$ (for $p=2$ use $v_{K'}(2)=e+1$).
Since $\sigma\otimes\chi$ and $\sigma'\otimes\chi'$ correspond as well, their root numbers agree. Hence $\Delta_K(\tau,\chi)=-1$.
\end{proof}

\subsection{Global twists with prescribed components}
For a finite set $\Sigma$ and prescribed quadratic characters $\chi_v$ of $F_v^\times$ for $v\in\Sigma$, put
\[
  \varepsilon_\Sigma(\pi,\chi)=
     \eps(\pi)\prod_{v\in\Sigma}\Delta_v(\pi_v,\chi_v).
\]
The symmetrically normalized function
$L^*(s,\pi\otimes\eta)=Q^{M_\eta(s-1/2)/2}L(s,\pi\otimes\eta)$
satisfies $L^*(s,\pi\otimes\eta)=\eps(\pi\otimes\eta)L^*(1-s,\pi\otimes\eta)$.

\begin{theorem}[Local-to-global criterion]\label{thm:prescribed}
For a global function field of any characteristic, the following are equivalent.
\begin{enumerate}
\item[\rm(a)] Infinitely many distinct separable quadratic extensions have characters $\eta$ with $\eta_v=\chi_v$ on $\Sigma$ and $r_\eta=1$, equivalently $(L^*)'(1/2,\pi\otimes\eta)\ne0$.
\item[\rm(b)] There is a quadratic Hecke character $\eta_0$ with $\eta_{0,v}=\chi_v$ on $\Sigma$ and $\eps(\pi\otimes\eta_0)=-1$.
\item[\rm(c)] Either $\varepsilon_\Sigma(\pi,\chi)=-1$, or there is a place $w_0\notin\Sigma$ at which $\pi_{w_0}$ is discrete series.
\end{enumerate}
When these conditions hold, for a suitable auxiliary place $\infty$ of degree $\di$ one can take families of distinct characters of cardinality $\asymp Q^{2m\di}$ for $p\ne2$ and $\asymp Q^{m\di}$ for $p=2$, with lower limiting proportion at least $1/4$ of simple central zeros. Moreover, the extensions in \textup{(a)} have positive lower density among all separable quadratic extensions ordered by conductor degree.
\end{theorem}

\begin{proof}
A simple zero forces sign $-1$ by the symmetric functional equation, so (a) implies (b).
If (c) fails, all places outside $\Sigma$ have trivial defect by Lemma~\ref{lem:local-dichotomy}(a). Equation~\eqref{eq:global-defect-prod} then gives sign $+1$ for every twist satisfying the local conditions, proving (b) implies (c).

Suppose (c) holds. When $\varepsilon_\Sigma(\pi,\chi)=+1$, add one discrete series place $w_0$ as in (c) and prescribe there a character of defect $-1$ by Lemma~\ref{lem:local-dichotomy}(b). Prescribe trivial characters at all remaining ramified places of $\pi$.
Weak approximation realizes this finite list. In odd characteristic the relevant square classes are open in $F_v^\times$.
In characteristic two the cosets of $\wp(F_v)$ are open in $F_v$ since $\fp_v\subset\wp(F_v)$. Formula~\eqref{eq:global-defect-prod} gives a witness $\eta_0$ for (b), possibly trivial.

Now apply Theorem~\ref{thm:odd-char} or~\ref{thm:char-two} to the fixed representation $\pi\otimes\eta_0$ with splitting on $\Sigma$, choosing the auxiliary place outside $\Sigma$ and the ramification sets of $\pi$ and $\eta_0$. Let $\lambda$ run over the entire family of distinct characters so obtained.
The map $\lambda\mapsto\eta_0\lambda$ is injective, gives the prescribed components at $\Sigma$, and satisfies
\[
 L(s,\pi\otimes(\eta_0\lambda))=L(s,(\pi\otimes\eta_0)\otimes\lambda).
\]
Removing at most one trivial product leaves the lower limiting proportion unchanged.

For the density statement apply Theorem~A to $\pi\otimes\eta_0$, requiring $\lambda$ to split at $\Sigma$ and at every place ramified for $\pi$ or $\eta_0$. Then $\ff(\eta_0\lambda)=\ff(\eta_0)+\ff(\lambda)$ since the ramification sets are disjoint. Corollary~\ref{cor:conductor} supplies $\gg Q^{N-\deg\ff(\eta_0)}$ products of conductor degree at most $N$ with a simple central zero, while $\#\mathcal E(N)\asymp Q^N$.
\end{proof}

\subsection{Approximation to specified targets}
For each $v\in\Sigma$ and $\delta_v>0$, let $B_v$ be the set
\[
 \begin{cases}
  \{x\in F_v^\times:|x-\alpha_v|_v<\delta_v\},&
                     p\ne2,\quad \alpha_v\in F_v^\times,\\
  \{x\in F_v:|x-\beta_v|_v<\delta_v\},&
                     p=2,\quad \beta_v\in F_v .
 \end{cases}
\]
Denote by $C_v$ the set of local quadratic characters represented by elements of $B_v$.

\begin{corollary}[Approximation at arbitrary radii]\label{cor:local-approx}
There is a separable quadratic extension with $r_\eta=1$ admitting a global representative in all the $B_v$ if and only if some tuple in $\prod_{v\in\Sigma} C_v$ satisfies Theorem~\ref{thm:prescribed}\textup{(c)}. Each $C_v$ is finite.
Whenever such an extension exists there are infinitely many, with the same quantitative conclusion as in that theorem.

For odd characteristic and $\delta_v\le|\alpha_v|_v$, $C_v$ consists only of the character of $\alpha_v$. For characteristic two and $\delta_v\le1$, it consists only of the character of $\beta_v$.
\end{corollary}

\begin{proof}
In odd characteristic the local square-class group is finite by Hensel's lemma and finiteness of the residue field. If $\delta_v\le|\alpha_v|_v$, then $x/\alpha_v\in1+\fp_v$ for every $x\in B_v$. If $\delta_v>|\alpha_v|_v$, every class has a representative in $B_v$ by multiplication by a sufficiently high even power of a uniformizer.
In characteristic two, the ball is compact and the quotient by $\wp(F_v)$ is discrete, so its image is finite. For $\delta_v\le1$ the differences $x-\beta_v$ lie in $\fp_v$.

A single extension with a simple zero has sign $-1$ and hence witnesses Theorem~\ref{thm:prescribed}(b) for its realized tuple. The implication (b) $\Rightarrow$ (c) gives necessity.

Conversely, represent an admissible tuple by $b_v\in B_v$. For any global parameter $b$ supplied by the theorem, solve $bu_v^2=b_v$ if $p\ne2$, or $b+\wp(u_v)=b_v$ if $p=2$. By weak approximation choose $a\in F^\times$ close enough to all $u_v$ that $ba^2$ or $b+\wp(a)$ lies in every $B_v$ without changing the character.
\end{proof}

\begin{remark}[The positive-sign obstruction]\label{rem:obstruction}
If Theorem~\ref{thm:prescribed}(c) fails, as for everywhere unramified $\pi$, all compatible twists have even central order and $(L^*)'(1/2,\pi\otimes\eta)=0$. By~\eqref{eq:func-eq},
\[
 L'(1/2,\pi\otimes\eta)
       =-\frac{M_\eta\log Q}{2}\, L(1/2,\pi\otimes\eta).
\]
For $M_\eta>0$ the ordinary derivative thus vanishes exactly when the central value does.
\end{remark}

\begin{remark}[Number field case]\label{rem:number-field-prescribed}
The qualitative equivalence in Theorem~\ref{thm:prescribed} holds over number fields with (a) stated for simple zeros and (c) including real discrete series. Lemma~\ref{lem:local-dichotomy} handles finite places. Complex places have no nontrivial quadratic character. At real places the sign character has defect $+1$ for principal series by Tate duality and $-1$ for discrete series since the twist is isomorphic to the original representation. Weak approximation gives (c) $\Rightarrow$ (b) as before. For (b) $\Rightarrow$ (a), apply Proposition~\ref{prop:number-field} to $\pi\otimes\eta_0$ with neighborhoods of one contained in the local squares at $\Sigma$, then multiply by $\eta_0$.
\end{remark}

\section*{Statements and Declarations}

\noindent\emph{Data and code availability.}
No external data are required. No theorem depends on numerical experiments or unpublished code.

\medskip
\noindent\emph{Use of AI and review status.} Google Gemini and OpenAI ChatGPT contributed to the literature search, mathematical ideas and proof development, computational checks, writing and editing.

\end{document}